\documentclass[11pt,twoside]{article}
\usepackage[letterpaper,textwidth=6.12in,textheight=8.86in,headheight=14pt,headsep=17pt,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb,amsthm}
\usepackage{microtype}
\usepackage{enumitem,booktabs,needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The equitable list coloring conjecture of Kostochka, Pelsmajer and West},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Equitable choosability of graphs of bounded maximum degree}}
\makeatletter
\def\ps@paper{%
  \def\@oddhead{\small\hfil\textsc{The equitable list coloring conjecture}\hfil\llap{\thepage}}%
  \def\@evenhead{\small\rlap{\thepage}\hfil\textsc{Qian Peng and Peiwei Wu}\hfil}%
  \let\@oddfoot\@empty\let\@evenfoot\@empty}
\makeatother
\setlist[enumerate]{label=\textup{(\arabic*)},leftmargin=2.1em,itemsep=3pt,topsep=5pt,parsep=0pt}
\allowdisplaybreaks[1]
\newtheorem*{mainthm}{Main Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{apptheorem}[lemma]{Theorem}

\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathcal D}
\newcommand{\F}{\mathcal F}
\newcommand{\HH}{\mathcal H}
\newcommand{\T}{\mathcal T}
\newcommand{\Mov}{\mathcal M}
\newcommand{\Fg}{\F_{\rm gen}}
\newcommand{\Af}{\A\setminus\A_0}
\newcommand{\hh}{\widehat h}
\newcommand{\eps}{\epsilon}
\newcommand{\Sig}{S_{\rm ign}}
\newcommand{\amax}{\alpha_R^{\max}}
\newcommand{\ds}{d^*}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\DeclareMathOperator{\idom}{idom}
\DeclareMathOperator{\desc}{desc}
\DeclareMathOperator{\ch}{ch}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\nolinkurl{#1}}}}
\definecolor{ink}{HTML}{174E65}
\definecolor{slate}{HTML}{485862}

\title{The equitable list coloring conjecture\\ of Kostochka, Pelsmajer and West}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 14, 2026}

\begin{document}
\maketitle
\begin{abstract}
We prove that if each vertex of an \(n\)-vertex graph of maximum degree
less than \(k\) is given a list of \(k\) colors, then there is a proper
coloring from the lists in which no color occurs more than
\(\lceil n/k\rceil\) times. This proves the equitable list coloring
conjecture of Kostochka, Pelsmajer and West. Starting with one color class
over capacity, we organize the possible moves by the classes that
every path to a vacancy must visit. A matching in the resulting
dominator forest bounds the size of a prefix in each regular tree.
Counting edges with different weights at their two ends makes a move
from the prefix into the remaining tail cost zero in the degree estimate.
\end{abstract}

\pdfbookmark[1]{Introduction}{intro}
\section*{Introduction}
A \(k\)-list assignment \(L\) on a graph \(G\) gives each vertex \(v\) a
set \(L(v)\) of \(k\) colors. A proper \(L\)-coloring chooses a color
from each list so that adjacent vertices have different colors. It is
\emph{equitable} if each color is used at most \(\lceil |V(G)|/k\rceil\)
times. A graph is \emph{equitably \(k\)-choosable} if every \(k\)-list
assignment admits such a coloring.

For ordinary equitable coloring one prescribes a common palette of
\(k\) colors and asks that the sizes of any two classes, including empty
ones, differ by at most one. Hajnal and Szemer\'edi~\cite{HS} proved
that \(k>\Delta(G)\) suffices. With vertex lists even the number of
colors used can be forced to exceed \(k\). In 2003, Kostochka, Pelsmajer and
West~\cite[Conjecture 1.1]{KPW} proposed that the same degree condition
still guarantees the upper bound on each class. We prove their conjecture.

\begin{mainthm}
Let \(r\ge0\) and \(k\ge r+1\) be integers, and let \(G\) be a
finite simple graph of order \(n\ge1\) with \(\Delta(G)\le r\).
For every list assignment \(L\) with \(|L(v)|\ge k\) at each
vertex, \(G\) has a proper \(L\)-coloring \(f\) satisfying
\[
 |f^{-1}(\xi)|\le s=\ceil{\frac nk}\qquad\text{for every color \(\xi\).}
\]
In particular, \(G\) is equitably \(k\)-choosable for every \(k\ge r+1\).
\end{mainthm}

The empty graph of order zero satisfies the conclusion vacuously.
For \(r\ge1\) the bound on \(k\) is sharp for \(K_{r+1}\) with identical lists.
The capacity is sharp by averaging for a common list of size \(k\).
We work at the given \(k\) throughout, since increasing \(k\) can
decrease the capacity.

\paragraph{Background.}
Kostochka, Pelsmajer and West~\cite[Theorem~1.1]{KPW} proved the
assertion for \(n\le 2k\). Pelsmajer~\cite{Pelsmajer} and Wang
and Lih~\cite{WL} independently settled the subcubic case.
Kierstead and Kostochka adapted their exchange proof of the ordinary
theorem~\cite{KK08} to lists. They proved the conjecture through
maximum degree seven and showed that \(k\ge r+2\) suffices for
\(n\ge r^3\)~\cite[Theorem~4(a),(c)]{KK13}. Kierstead, Kostochka
and Xiang~\cite{KKX} proved the conjecture for planar graphs.
Our earlier bounds~\cite[Theorems~2 and~3]{PW} are
\[
           k\ge r+1+\ceil{\frac{17+\sqrt{48r+481}}{6}}
\]
for \(r\ge1\) and \(k\ge r+1\) for \(1\le r\le21\), at every order.

\paragraph{The obstacle at zero surplus.}
We seek a path of moves from a class of size \(s+1\) to one of
size less than \(s\). A class with a path to a vacancy is
\emph{accessible}. Each vertex in an inaccessible class must meet
every accessible class on its list. Replacing a unique neighbor
by this vertex may open a new path, but it may also block an old one.
We fix one route from each accessible class, then record in a second
forest the classes unavoidable on \emph{every} route. As in~\cite{PW},
the obstructions to exchange force a matching of edges common to
the two forests.

A large matching still permits long paths. Near the root of such a path
one vertex may have moves to almost the entire path. The numerical
example of~\cite[Theorem~4]{PW} shows why the earlier counts leave
room for this at \(k=r+1\). We count accessible edges from both ends
with separate weights. In Lemma~\ref{lem:reverse} a move \(W\to Q\)
in a controlled tree costs at most \(1+\rho_W-\rho_Q\). It costs
nothing if \(\rho_W=0\) and \(\rho_Q=1\). Lemma~\ref{lem:prefix}
places this change of weight where the matching bounds the number
of classes left on the root side. Section~\ref{sec:global} completes
the proof. Section~\ref{sec:paths} returns to the example.

\paragraph{Related results.}
In subsequent work we adapted this argument to prove strong equity,
which also limits the number of colors attaining \(s\) to
\(n-(s-1)k\)~\cite[Theorem~B]{SEL}. We later gave a polynomial-time
algorithm achieving both bounds~\cite[Theorem~1]{ALG}.
Appendix~\ref{sec:appendix} makes the present proof self-contained.

\begin{table}[!b]
\centering\small
\caption{Principal notation for the coloring and the two forests.}
\label{tab:notation}
\smallskip
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}ll@{}}
\toprule
Symbols & Meaning & Section\\
\midrule
\(\A_0,\A,\B,\B'\) & Short, accessible, inaccessible, reachable from \(V^+\) & \ref{sec:extremal}\\
\(a,b,c,z,p\) & \(k-b,\ |\B|,\ |\Af|,\ a-c,\ ks-n\) & \ref{sec:extremal}\\
\(\HH,m,M\) & Heavy classes, their number, total omissions on \(B\) & \ref{sec:deletion}\\
\(\gamma,\eps,\hh\) & \(b+m,\ a-m-1,\ a-m+1\) & \ref{sec:deletion}\\
\(\F,\Fg,\D\) & Chosen moves, genuine edges, immediate dominators & \ref{sec:extremal}--\ref{sec:dom}\\
\(O_Z,I_Z,N_Z\) & Outgoing units, incoming units, bad vertices in \(Z\) & \ref{sec:exchange}--\ref{sec:dom}\\
\(E_Z,T_Z\) & Excess charge and sum of degree deficits in \(Z\) & \ref{sec:dom}\\
\(\C,c_*\) & Controlled full classes and their number & \ref{sec:dom}\\
\(\lambda_Z,\rho_Z\) & Recipient weight and reverse weight & \ref{sec:dom}\\
\(f_R,\alpha_W\) & Prices at a short root and a controlled full class & \ref{sec:dom}\\
\(F,j\) & Total root price and total reverse weight & \ref{sec:dom}\\
\(d_i,\ell_i,x_i\) & Full classes, deficiency and prefix size of \(T_i\) & \ref{sec:trees}--\ref{sec:global}\\
\(X,L_+,\eta\) & Total prefix size, trees with \(x_i=\ell_i+1\), shortfall & \ref{sec:global}\\
\bottomrule
\end{tabular*}
\end{table}
\clearpage

\section{The extremal coloring}\label{sec:extremal}
We may discard all but \(k\) colors from each list. We assume only
\(\Delta(G)\le k-1\). Write \(N(v)\) for the neighborhood of \(v\)
and \(d_U(v)=|N(v)\cap U|\) for a set of vertices \(U\).

\begin{lemma}[Small capacities]\label{lem:small}
The Main Theorem holds when \(s\le2\).
\end{lemma}
\begin{proof}
If \(n\le k\), choose distinct colors greedily. Otherwise \(k<n\le2k\).
By Theorem~\ref{thm:hs}, partition \(V(G)\) into \(k\) independent
sets of size at most two. Whenever the two vertices of a part have
a common available color, give them that color, remove the part and
delete the color from all remaining lists.

Let \(j\) parts remain when this procedure stops. Every remaining
list has size at least \(j\), and the two lists in each remaining
pair are disjoint. A nonempty set of at most \(j\) remaining vertices
therefore sees at least \(j\) colors in its union of lists. A larger
set contains a whole pair and sees at least \(2j\) colors, as many as
the total number of vertices remaining or more. By
Theorem~\ref{thm:hall} the remaining vertices can be given distinct
colors. This also covers \(j=0\).
\end{proof}

By Lemma~\ref{lem:small} we may now assume \(s\ge3\).
Suppose the conclusion fails. Fix the vertex set and the lists
and choose, among spanning subgraphs for which the conclusion fails,
one with the fewest
edges. Continue to call it \(G\). An edgeless graph can be colored greedily, since filling all
\(k\) colors of the next list to capacity would already require
\(ks\ge n\) vertices. Delete an edge \(uv\) and take an equitable
\(L\)-coloring of \(G-uv\). Then \(u\) and \(v\) have the same color.
Restore the edge and recolor \(u\) with a listed color absent from
\(N(u)\), which exists since \(d_{V(G)}(u)<k\). This gives a proper
coloring with one \emph{excess class} \(V^+\) of size \(s+1\) and
every other class of size at most \(s\). Indeed, a smaller new class
would give the desired coloring.

\paragraph{Moves and accessibility.}
Identify a used color with its vertex class. In particular \(Z\in L(v)\)
means that the color of \(Z\) is listed at \(v\). An unused color is
called empty. In a coloring of the above type a nonempty class is
\emph{short} if its size is less than \(s\), and \emph{full} if its
size is \(s\). The \emph{move digraph} has the nonempty classes as
vertices. For distinct \(X,Y\) there is an arc \(X\to Y\) if some
\(v\in X\) lists \(Y\) and has \(d_Y(v)=0\). Such a vertex
\emph{witnesses} the arc.

Let \(\A_0\) be the family of short classes. A class is \emph{accessible}
if it has a directed path, possibly of length zero, to \(\A_0\).
Write \(\A\) for the accessible classes and \(\B\) for the other
classes, and put \(A=\bigcup_{X\in\A}X\) and \(B=\bigcup_{Y\in\B}Y\).
Among the proper colorings with one excess class and all other
classes of size at most \(s\), maximize
\[
                         (|\A_0|,|A|)
\]
in lexicographic order. Both the excess color and the set of used colors may vary in this
choice. We keep the maximizing coloring fixed.

On a simple path \(X_0\to\cdots\to X_t\) ending at a short class,
move one witness of each arc, starting with the last arc and working
backwards. At the time of each move the target is a subset of its
original class. Each internal class loses and gains one vertex. We may always
stop at the first short class.
We call this operation a \emph{shift}. In particular, a path from
\(V^+\) to \(\A_0\) would give an equitable coloring. Thus the family
\(\B'\) of classes reachable from \(V^+\), including \(V^+\), lies
in \(\B\). Write \(B'=\bigcup_{Y\in\B'}Y\) and set
\[
 b=|\B|,\qquad b'=|\B'|,\qquad a=k-b,\qquad p=ks-n\in\{0,\dots,k-1\}.
\]
Let \(c=|\Af|\) be the number of accessible full classes and put
\(z=a-c\). Counting vertices gives
\begin{equation}\label{eq:sizes}
\begin{aligned}
 |B|&=bs+1, & |B'|&=b's+1,\\
 |A|&=as-1-p, & \sum_{R\in\A_0}|R|&=zs-1-p .
\end{aligned}
\end{equation}
In particular \(b\ge b'\ge1\) and \(a\ge z\ge1\). The parameter
\(a\) need not be the number of accessible colors.

\Needspace{5\baselineskip}
\begin{lemma}[Unused colors and a forest of moves]\label{lem:unused}
\leavevmode
\begin{enumerate}
\item Only vertices in singleton short classes can list empty colors.
\item For \(y\in B\) let \(o_y=|\B\setminus L(y)|\).
Then \(y\) lists exactly \(a+o_y\) accessible classes and
\begin{equation}\label{eq:Bdegree}
                         d_B(y)\le b-1-o_y .
\end{equation}
Moreover \(|\A|\ge a\) and \(|\A_0|\ge z\).
\item Choose a spanning forest \(\F\) of moves on \(\A\), directed
towards the roots \(\A_0\), and a witness \(p_W\in W\) of each
arc from a full class \(W\) to its parent. Every root with a child
in \(\F\) has size \(s-1\).
\end{enumerate}
\end{lemma}
\begin{proof}
Moving a vertex of \(V^+\) to an empty color would finish the coloring.
Moving a vertex of a full class to an empty color would create two
short classes. Splitting a short class of size at least two in this
way would increase the number of short classes by one. Both increases
contradict the first extremal choice.

Thus \(y\in B\) lists \(k-(b-o_y)=a+o_y\) accessible colors.
It meets each such class, since a move into it would make its own
class accessible. This proves \eqref{eq:Bdegree} and
\(|\A|\ge a\), whence \(|\A_0|=|\A|-c\ge z\).

For each full accessible class, choose an arc decreasing the
distance to \(\A_0\) by one. These arcs give the required forest.
If a full class admitted a move to a short class of size at most
\(s-2\), the source would become short and the target would remain
short. This again contradicts the first extremal choice.
\end{proof}

\section{Deletion on the inaccessible side}\label{sec:deletion}
Call \(y\in B\) \emph{deletable} if \(G[B\setminus\{y\}]\) can be
properly colored from its lists using each color of \(\B\) exactly
\(s\) times. Every \(y\in B'\) is deletable. If \(y\notin V^+\),
delete it and shift on a simple path from \(V^+\) to its old class,
which now has a vacancy. For \(y\in V^+\) deletion alone suffices.

Set \(M=\sum_{y\in B}o_y\). The following deletion criterion is due to
Wu and Peng~\cite[Lemma~3.2]{WP10}. We give an averaging proof.

\begin{lemma}[Few omissions]\label{lem:omissions}
If \(M<b\), every vertex of \(B\) is deletable.
\end{lemma}
\begin{proof}
Fix \(y\in B\). By \eqref{eq:Bdegree}, the graph on
\(B\setminus\{y\}\) has order \(bs\) and maximum degree at most
\(b-1\). Theorem~\ref{thm:hs} partitions it into \(b\) independent
sets of size \(s\). Assign the \(b\) colors of \(\B\) to the parts
by a uniformly random bijection. The expected number of vertices
receiving colors absent from their lists is
\[
           \frac1b\sum_{x\in B\setminus\{y\}}o_x\le M/b<1.
\]
Some bijection therefore has no violations.
\end{proof}

Use the following family of \emph{heavy} classes and its union.
\[
 \HH=\begin{cases}
       \B &\text{if }M<b,\\
       \B'&\text{if }M\ge b,
     \end{cases}
 \qquad H=\bigcup_{Y\in\HH}Y .
\]
We call vertices in \(H\) heavy and those in \(B\setminus H\) light.
Thus we use all of \(B\) whenever deletion is guaranteed by the
omission count. If we use a proper subset, the omissions themselves
will contribute to the final inequality.
Define
\begin{equation}\label{eq:parameters}
 m=|\HH|,\quad \gamma=b+m,\quad \eps=a-m-1,\quad
 \hh=a-m+1=\eps+2 .
\end{equation}
In particular \(1\le m\le b\), and
\begin{equation}\label{eq:dichotomy}
                         b=m\quad\text{or}\quad M\ge b .
\end{equation}
We have \(|H|=ms+1\), and every \(y\in H\) is deletable by
Lemma~\ref{lem:omissions} or the shift in \(\B'\). Also,
\(y\) meets every listed class outside \(\HH\). Indeed, no arc
leaves \(\B\) by inaccessibility, and no arc leaves \(\B'\) by
reachability.

For \(y\in H\) write
\[
 d_y=d_H(y),\qquad o_y^{\HH}=|\HH\setminus L(y)|,\qquad
 \delta_y=m-1-d_y .
\]
Let \(t_y\) count listed accessible classes in which \(y\) has at
least two neighbors, and \(u_y\) unlisted accessible classes in which
it has at least one. The \(k-m+o_y^{\HH}\) listed classes outside
\(\HH\) each require a neighbor. Thus
\[
 d_y+k-m+o_y^{\HH}+t_y+u_y\le k-1,\qquad
 o_y^{\HH}+t_y+u_y\le\delta_y .
\]
For \(y\in B\) and \(v\in Z\in\A\), call \((y,v)\) a \emph{solo hit}
if \(Z\in L(y)\) and \(N(y)\cap Z=\{v\}\). We call \(y\) its payer
and \(v\) its recipient. For a heavy payer \(y\), the number of
solo hits is
\[
                  s_y=a+o_y-t_y\ge a-t_y\ge a-\delta_y .
\]

\section{Domination, solo exchanges and a matching}\label{sec:exchange}
Hereafter an unqualified full class is one in \(\Af\).
For distinct \(P,X\in\A\), say that \(P\) \emph{dominates} \(X\)
if every path from \(X\) to \(\A_0\) visits \(P\). Put
\[
       e(P)=|\{X\in\A\setminus\{P\}: P\text{ dominates }X\}|.
\]
Call an edge \(W\to Z\) of \(\F\) \emph{genuine} if \(Z\) dominates
\(W\). Mark a heavy solo hit \((y,v)\), with \(v\in Z\), if there
is a genuine edge \(W\to Z\) with \(yp_W\in E(G)\). The point of
the mark is that placing \(y\) in \(Z\) blocks the chosen witness
of this edge.

\Needspace{5\baselineskip}
\begin{lemma}[Solo exchange]\label{lem:solo}
\leavevmode
\begin{enumerate}
\item No fixed witness \(p_W\) has a deletable solo payer.
\item If \((y,v)\) is an unmarked heavy solo hit with \(v\in Z\),
then \(v\) lists no empty color and has no move to another
accessible class.
\item For such a hit, every other solo payer \(y_0\in B\) of \(v\)
is adjacent to \(y\).
\end{enumerate}
\end{lemma}
\begin{proof}
For (1), suppose \(y\) is a deletable solo payer of \(p_W\).
Balance \(B\setminus\{y\}\) in the colors of \(\B\). Shift along
the forest path from \(W\) to its short root, using \(p_W\) for
the first arc. Now \(y\) can occupy the vacated place in \(W\).
The result is equitable, a contradiction.

For (2), balance \(B\setminus\{y\}\) as above and replace \(v\)
by \(y\) in \(Z\), leaving \(v\) uncolored. Write
\(Z'=(Z\setminus\{v\})\cup\{y\}\). This is independent by the
solo condition. We claim that all classes of \(\A\) still reach a
short class using only colors of \(\A\).

Paths avoiding \(Z\) are unchanged. The class \(Z'\) itself is
short if \(Z\) was short. If \(Z\) was full, then \(p_Z\ne v\)
by (1), and \(p_Z\) still witnesses the move to the parent of
\(Z\), whose forest path avoids \(Z\). Finally, suppose \(Z\)
dominates \(X\). Follow the forest path from \(X\) until its last
edge \(W\to Z\) into \(Z\). The edge is genuine, for an avoiding
path from \(W\) could be appended to the prefix from \(X\) to give
a walk avoiding \(Z\), hence also a path avoiding \(Z\). Since
the hit is unmarked, \(p_W\) is nonadjacent to \(y\). It therefore
still witnesses \(W\to Z'\), and the preceding edges are unchanged.
This proves the claim.

An empty listed color would now accommodate \(v\). If \(v\) originally
had a move to \(U\in\A\setminus\{Z\}\), the class \(U\) is unchanged.
First shift from \(U\) to a short class in the partial coloring,
using a path of length zero if \(U\) is short. The shift adds no
vertex to \(U\), so \(v\) can be inserted. Both possibilities give
an equitable coloring.

For (3), suppose \(y_0\ne y\) is another solo payer of \(v\) and
\(yy_0\notin E(G)\). Let \(C'\) be the class of \(y_0\) in the
balanced coloring of \(B\setminus\{y\}\). Now \(y_0\) witnesses
\(C'\to Z'\), so \(C'\) is accessible. Since \(k>d_{V(G)}(v)\),
some color in \(L(v)\) is absent from the colored neighborhood of
\(v\). The color of \(Z'\) is present on \(y\), and that of \(C'\)
on \(y_0\). If the missing color is empty or belongs to \(\A\),
we can insert
\(v\), shifting first if necessary. Otherwise inserting \(v\) makes
a class in \(\B\setminus\{C'\}\) the sole excess class. The short
colors are unchanged, and all the paths just obtained in
\(\A\cup\{C'\}\) survive. At least \(|A|+s\) vertices are now in
accessible classes, contradicting the second extremal choice.
\end{proof}

Call \(v\in A\) \emph{good} if it receives an unmarked heavy solo
hit, and \emph{bad} otherwise. For a good vertex, fix such a payer
\(y^*\). All its heavy solo payers belong to the closed neighborhood
of \(y^*\) in \(G[H]\), of size \(1+d_{y^*}\le m\). Every fixed
witness is bad.

For each heavy solo hit \((y,v)\) at a bad vertex of \(Z\), choose
one genuine child \(W\) certifying its mark. Transfer one unit from
\(Z\) to \(W\). Denote by \(O_Z\) the number of units sent from \(Z\)
and by \(I_W\) the number received by \(W\). The \(I_W\) payers
are distinct, since a given payer has at most one solo hit in the
unique forest parent of \(W\). Each is adjacent to \(p_W\), so none
can have a solo hit in \(W\), by Lemma~\ref{lem:solo}(1).

\paragraph{Counting the hits left by a partial cover.}
A marked hit uses two classes, its own and a child certifying the
mark. For a fixed payer these pairs are disjoint. We count what
remains when a set of classes meets some or all of the pairs.

\begin{lemma}[Matching of genuine edges]\label{lem:matching}
We have
\begin{equation}\label{eq:hhat}
                   \hh\le m,\qquad\text{equivalently}\qquad 2m\ge a+1 .
\end{equation}
If \(\hh>0\), the subforest \(\Fg\) of genuine edges contains a
matching of size at least \(\hh\).
\end{lemma}
\begin{proof}
Assign nonnegative weights \(w_y\) to the vertices of \(H\), of sum
at most one on each clique of \(G[H]\), such that
\(\sum_{y\in H}w_y(1+d_y)\ge |H|\).
For example, take the indicator of a maximal independent set, whose
closed neighborhoods cover \(H\). Another choice, used in
Section~\ref{sec:paths}, is \(w_y=1/(1+d_y)\), since each vertex of
a clique of order \(t\) has \(1+d_y\ge t\). Put \(x=\sum_{y\in H}w_y-s\).
As \(1+d_y=m-\delta_y\), we have
\begin{equation}\label{eq:coverJ}
             0\le\sum_{y\in H}w_y\delta_y\le mx-1,\qquad x>0 .
\end{equation}

Let \(\Omega\) be any set of nonisolated vertices of \(\Fg\) and
write \(u=|\Omega|\). Let \(b_y(\Omega)\) count genuine edges
\(W\to Z\) with both ends outside \(\Omega\) and \(yp_W\in E(G)\).
We claim that
\begin{equation}\label{eq:partial}
 \sum_{y\in H} w_y b_y(\Omega)
      \ge (a-m-u)x+c-u+2+p .
\end{equation}
For each marked hit of \(y\), pair its class with one marking child.
These children are distinct by the unique parent property, and none
is a solo-hit class of \(y\) by Lemma~\ref{lem:solo}(1). Regard the
unmarked hits as singletons. At most \(u\) of the disjoint pairs
and singletons meet \(\Omega\), and at most \(b_y(\Omega)\) pairs
avoid it. This leaves at least \(a-\delta_y-u-b_y(\Omega)\) unmarked
hits outside \(\Omega\).

At each recipient the unmarked payers form a clique by
Lemma~\ref{lem:solo}(3), so their total weight is at most one.
The \(c\) fixed witnesses receive no such hits. Each class in
\(\Omega\) removes exactly \(s-1\) possible recipients, since a
full class contains one fixed witness and a nonisolated short class
has size \(s-1\). Hence
\[
 (a-u)(s+x)-(mx-1)-\sum_{y\in H}w_y b_y(\Omega)
          \le |A|-c-u(s-1).
\]
Using \eqref{eq:sizes} gives \eqref{eq:partial}.

For \(\Omega=\varnothing\), each child counted by \(b_y(\varnothing)\)
contains a neighbor of \(y\) and cannot be a solo-hit class of \(y\).
Thus \(b_y(\varnothing)\le t_y+u_y\le\delta_y\). Combining
\eqref{eq:coverJ} and \eqref{eq:partial} gives
\[
                         (2m-a)x\ge c+3+p>0 ,
\]
which proves \eqref{eq:hhat} by integrality.

Now take a minimum vertex cover of \(\Fg\). It contains no isolated
vertex, \(u\le c\) since the full classes cover every edge, and
\(b_y(\Omega)=0\) for every \(y\). Thus
\[
                     (u-a+m)x\ge c-u+2+p>0 ,
\]
so \(u\ge a-m+1=\hh\). In a forest a matching of size \(u\) exists.
Indeed, delete a leaf and its neighbor, extend an inductively obtained
matching by their edge, and extend a cover of the same size by the
neighbor. Starting with the edgeless forest this gives a matching
and a cover of equal size, necessarily optimal.
\end{proof}

\section{The dominator forest and the reverse count}\label{sec:dom}
\subsection{The forest of unavoidable classes}
Adjoin a sink \(r_0\) to the move digraph on \(\A\), with an arc
\(R\to r_0\) for each \(R\in\A_0\). Every class reaches \(r_0\).
For a vertex \(X\) let \(S(X)\) be the set of its \emph{strict
dominators}, the vertices other than \(X\) on every directed path
from \(X\) to \(r_0\). On classes this agrees with
Section~\ref{sec:exchange}, since paths to short classes extend by
one arc to the sink and every path to the sink ends with such an arc.
Reversing the arcs gives the usual rooted formulation~\cite{LT}.
We construct the tree directly in the original direction.

Write \(\D\) for the \emph{dominator forest} obtained by deleting
\(r_0\) from the tree in Lemma~\ref{lem:dom}(1), and \(\idom(W)\)
for the parent of a nonroot \(W\) in \(\D\).
Figure~\ref{fig:dom} illustrates how a full class can be a root.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.9cm,font=\small,
  cl/.style={circle,draw=slate,line width=.65pt,fill=white,inner sep=0pt,minimum size=6mm},
  sh/.style={cl,rectangle,draw=ink,fill=ink!9},
  arc/.style={-{Stealth[length=4.4pt,width=4pt]},line width=.65pt,slate},
  edgeD/.style={line width=.85pt,ink}]
\begin{scope}
 \node at (2.5,3.72) {Moves towards a vacancy};
 \node[sh] (R) at (1,2.7) {\(R\)};
 \node[sh] (S) at (4,2.7) {\(S\)};
 \node[cl] (P) at (1,1.4) {\(P\)};
 \node[cl] (X) at (.15,.05) {\(X\)};
 \node[cl] (Y) at (1.85,.05) {\(Y\)};
 \node[cl] (U) at (3.55,1.4) {\(U\)};
 \node[cl] (V) at (3.55,.05) {\(V\)};
 \draw[arc] (P)--(R);
 \draw[arc] (X)--(P);
 \draw[arc] (Y)--(P);
 \draw[arc] (X)--(Y);
 \draw[arc] (U)--(R);
 \draw[arc] (U)--(S);
 \draw[arc] (V)--(U);
\end{scope}
\draw[black!25] (5.35,-.37)--(5.35,3.95);
\begin{scope}[xshift=6.05cm]
 \node at (2.5,3.72) {Immediate dominators};
 \node[sh] (R) at (1,2.7) {\(R\)};
 \node[sh] (S) at (4.65,2.7) {\(S\)};
 \node[cl] (P) at (1,1.4) {\(P\)};
 \node[cl] (X) at (.15,.05) {\(X\)};
 \node[cl] (Y) at (1.85,.05) {\(Y\)};
 \node[cl] (U) at (3.2,2.7) {\(U\)};
 \node[cl] (V) at (3.2,1.4) {\(V\)};
 \draw[edgeD] (X)--(P)--(Y) (P)--(R) (V)--(U);
\end{scope}
\end{tikzpicture}
\caption{Squares are short classes. The move \(X\to Y\) can be
bypassed, but every route from \(X\) passes through \(P\).
Thus \(\idom(X)=P\) and \(\T(X)=\{P,Y\}\). The two exits of \(U\)
make it a full root after the common sink is removed.}
\label{fig:dom}
\end{figure}

\Needspace{15\baselineskip}
\begin{lemma}[Dominator forest]\label{lem:dom}
\leavevmode
\begin{enumerate}
\item Let \(r_0\) be a sink reachable from every vertex of a
finite digraph. There is a unique tree on the same vertices rooted at
\(r_0\) in which the strict ancestors of each \(X\) are exactly
\(S(X)\). In our forest \(\D\) every short class is a root, and
the strict descendants \(\desc_{\D}(P)\) are exactly the \(e(P)\)
classes dominated by \(P\).
\item Every genuine edge \(W\to P\) has \(\idom(W)=P\).
In particular \(\Fg\) is a subforest of \(\D\).
\item If \(P=\idom(W)\), every accessible move target of a vertex
in \(W\) belongs to
\begin{equation}\label{eq:targets}
 \T(W)=\bigl(\{P\}\cup\desc_{\D}(P)\bigr)\setminus\{W\},
 \qquad |\T(W)|=e(P).
\end{equation}
\item Transfers run from parents to children in \(\D\). No transfer
crosses components, and \(I_W=0\) at a full root.
\item If \(R\in\A_0\) and \(e(R)>0\), then \(|R|=s-1\).
\end{enumerate}
\end{lemma}
\begin{proof}
For (1), a walk avoiding a given vertex yields a simple path
avoiding it, by deleting the segments between repeated vertices.
Fix \(X\ne r_0\) and a simple path from \(X\) to \(r_0\). It contains
all of \(S(X)\), including \(r_0\). Suppose \(P,Q\in S(X)\) occur
in that order, with \(P\ne Q\). Then \(Q\in S(P)\). Indeed, the
prefix ending at \(P\) avoids \(Q\), so appending any \(Q\)-avoiding
path from \(P\) to the sink would contradict \(Q\in S(X)\).
The suffix starting at \(Q\) avoids \(P\), so \(P\notin S(Q)\).
The same argument on any other simple path rules out the reverse
order. Thus the first member \(P\) of \(S(X)\) is unique.

Make \(P\) the parent of \(X\). We have
\[
                         S(P)=S(X)\setminus\{P\}.
\]
Indeed, every later member belongs to \(S(P)\) by the preceding
argument. Conversely, a member of \(S(P)\) differs from \(X\)
because the suffix from \(P\) avoids \(X\), and lies on every
path from \(X\) to the sink because each such path passes through
\(P\). Each parent step thus removes exactly one member. Since
\(S(r_0)=\varnothing\) and every other set contains \(r_0\),
iteration ends at \(r_0\). The parent edges connect all vertices
to \(r_0\), with one edge per nonroot, hence form a tree. The
identity shows that its strict ancestors of \(X\) exhaust \(S(X)\).
These ancestor sets determine the tree, since the parent is the
unique strict ancestor with no other ancestor of \(X\) strictly
between it and \(X\). Deleting the sink preserves all ancestor
relations between classes.
For a short \(R\), the arc \(R\to r_0\) gives \(S(R)=\{r_0\}\).

For (2), a genuine edge \(W\to P\) gives \(P\in S(W)\).
The path in \(\F\) from \(W\) to its short root, extended to \(r_0\),
is simple and begins with this edge. Thus \(P\) is the first strict
dominator of \(W\). The converse need not hold. If the only moves
are \(W\to U,W\to V,U\to R,V\to R\) with \(R\) the sole short
class, then \(\idom(W)=R\) although \(W\to R\) is absent.

For (3), suppose \(W\to Q\) with \(Q\in\A\) and \(Q\ne P\).
If \(Q\) had a path to \(r_0\) avoiding \(P\), prefixing it by
\(W\to Q\) would give a walk avoiding \(P\), contradicting
\(P\in S(W)\) even if the walk revisited \(W\). Thus \(Q\) is
a strict descendant of \(P\). Since moves exclude \(W\) itself,
the candidate set replaces \(W\) by \(P\) among the \(e(P)\)
descendants. This proves containment and the stated cardinality.

For (4), each unit sent from \(P\) to \(W\) was assigned to a
genuine edge \(W\to P\) certifying a mark. By (2) this sends the
unit from \(\idom(W)\) to its child \(W\), within one component.
A full root has no parent and so receives no unit.

For (5), choose \(X\) dominated by \(R\). The path in \(\F\)
from \(X\) to its short root must visit \(R\), hence ends there.
Since \(X\ne R\), its last edge gives \(R\) a child in \(\F\).
Lemma~\ref{lem:unused}(3) gives \(|R|=s-1\).
\end{proof}

Let \(u_d\) be the number of nontrivial components of \(\D\)
with a short root. By \eqref{eq:sizes} and Lemma~\ref{lem:dom}(5),
\(u_d(s-1)\le zs-1-p\). Since \(z\ge1\) and \(s\ge3\),
\begin{equation}\label{eq:roots}
 u_d(s-1)\le zs-1,\qquad
 u_d\le z+\frac{z-1}{s-1}\le\frac{3z-1}{2}.
\end{equation}

\subsection{Two bounds on the charge of a full class}
As in the discharging argument of~\cite{KK13}, each heavy vertex
sends two units and each light vertex one unit to \emph{each} listed
accessible class. Divide the payment to \(Z\) equally among the
payer's neighbors in \(Z\). Write \(\ch(v)\) for the amount received
by \(v\) and \(\ch(Z)=\sum_{v\in Z}\ch(v)\). The transfers of
Section~\ref{sec:exchange} will be accounted for separately.
For \(v\in Z\in\A\) put
\[
 \begin{aligned}
 E_Z&=\ch(Z)-\gamma|Z|, & \tau_v&=a-1-d_A(v),\\
 N_Z&=|\{v\in Z:v\text{ is bad}\}|, & T_Z&=\sum_{v\in Z}\tau_v .
 \end{aligned}
\]
The degree bound gives
\begin{equation}\label{eq:recipient}
                           d_B(v)\le b+\tau_v .
\end{equation}
Let \(M_H=\sum_{y\in H}o_y\). Counting payments at their sources
and using \eqref{eq:sizes}, we obtain
\begin{equation}\label{eq:total}
\begin{aligned}
 \sum_{Z\in\A}E_Z
 &=a(|B|+|H|)+M+M_H-\gamma|A|\\
 &=2a+\gamma(1+p)+M+M_H .
\end{aligned}
\end{equation}

A neighbor contributes at most one unit to \(v\), apart from one
extra unit on each heavy solo hit. A good vertex receives at most
\(m\) such extra units, so its charge is at most \(\gamma+\tau_v\).
At a bad vertex each extra unit gives rise to an outgoing transfer.
After subtracting these units, its charge is at most \(b+\tau_v\).
Thus
\begin{equation}\label{eq:out}
                     E_Z\le T_Z-mN_Z+O_Z .
\end{equation}
In a full class \(W\), the \(I_W\) distinct payers responsible for
incoming transfers have no solo hit there. So the number of extra
units is at most \(ms+1-I_W\). Adding this to
\(\sum_{v\in W}d_B(v)\le bs+T_W\) gives the second bound
\begin{equation}\label{eq:in}
                     E_W\le 1+T_W-I_W .
\end{equation}
A single class receives at most \(|B|+|H|=\gamma s+2\) units in
total. In particular,
\begin{align}
 E_W&\le 2 &&\text{if \(W\) is full},\label{eq:capfull}\\
 E_R&\le \gamma+2 &&\text{if \(|R|=s-1\)}.\label{eq:capshort}
\end{align}
For each full class \(W\), take \(\alpha_W\in[0,1]\) times
\eqref{eq:out} plus \(1-\alpha_W\) times \eqref{eq:in}. Then
\begin{equation}\label{eq:mixture}
 E_W\le 1-\alpha_W+T_W-m\alpha_W N_W
               +\alpha_W O_W-(1-\alpha_W)I_W .
\end{equation}

For \(v\in Z\in\A\), denote its set of accessible moves by
\[
 \Mov(v)=\{Q\in L(v)\cap(\A\setminus\{Z\}):d_Q(v)=0\}.
\]
A vertex listing no empty color lists at least \(a-1\) accessible
classes other than its own. Hence \(\tau_v\le|\Mov(v)|\) at each
such vertex. In particular, \(\tau_v\le0\) at every good vertex by
Lemma~\ref{lem:solo}(2).

\begin{lemma}\label{lem:nontrivial}
We have \(c\ge1\) and \(z\ge2\). Consequently \(a\ge3\) and \(m\ge2\).
\end{lemma}
\begin{proof}
If \(c=0\), no genuine edge exists. Lemma~\ref{lem:matching} gives
\(\hh\le0\), so \(a-1-m\le-2\). There are no transfers. At a bad
vertex \(\tau_v-m\le a-1-m<0\), and at a good vertex \(\tau_v\le0\).
Summing \eqref{eq:out} contradicts \eqref{eq:total}.

Suppose \(z=1\). Since \(c\ge1\), some root \(R\) has a child in
\(\F\), so \(|R|=s-1\). By \eqref{eq:sizes} the total size of all
short classes is \(s-1-p\). Thus \(p=0\) and \(\A_0=\{R\}\).
Every class has size at least \(s-1\ge2\), so no empty color is
listed. There are \(c+1+b=k\) used colors. All lists coincide,
and Theorem~\ref{thm:hs} gives a contradiction. Now \(a=c+z\ge3\)
and \(2m\ge a+1\) by \eqref{eq:hhat}.
\end{proof}

\subsection{Counting accessible edges from both ends}
To apply \eqref{eq:mixture} we must bound a sum of terms \(T_W\).
A direct estimate would charge each bad vertex in \(W\) for every
class in \(\T(W)\). Instead, we count some of the edges contributing
to \(d_A(v)\) from the opposite end. The next lemma permits an
independent choice of how much of the degree to count in reverse.
In particular, a class omitted from the sum of degree bounds can
still supply a lower bound on the edges entering the sum.

Select any of the nontrivial components of \(\D\) with a short
root and call them \emph{controlled}. Let \(\C\) be their set of
full classes, and \(c_*=|\C|\). All other full classes are
\emph{ignored}, including all classes in components with full root.
A root price \(f_R\in[0,1]\) for each \(R\in\A_0\) specifies how
much of \eqref{eq:capshort} to use. Require \(f_R=0\) if \(e(R)=0\)
and \(f_R=1\) if \(R\) roots a nontrivial component that is ignored.
Put \(F=\sum_{R\in\A_0} f_R\) and define
\begin{equation}\label{eq:lambda}
 \lambda_Z=
 \begin{cases}
 1-f_Z & Z\in\A_0,\\
 1 & Z\in\C,\\
 0 & Z\text{ is an ignored full class}.
 \end{cases}
\end{equation}
Independently choose \(\rho_Z\in[0,1]\) for each \(Z\in\A\),
requiring \(\rho_Z=0\) at every root of \(\D\), short or full.
Put \(j=\sum_{W\in\Af}\rho_W\). For \(W\in\C\) define
\begin{equation}\label{eq:effective}
              \ds(W)=\sum_{Q\in\T(W)}(1+\rho_W-\rho_Q).
\end{equation}

\begin{lemma}[Simultaneous reverse count]\label{lem:reverse}
For the choices above,
\begin{equation}\label{eq:reverse}
\begin{aligned}
 \sum_{Z\in\A}\lambda_ZT_Z
 &\le j(F-1-p)+(a-1-j)\sum_{R\in\A_0}(1-f_R)N_R\\
 &\hspace{1.6em}+\sum_{W\in\C}\ds(W)N_W .
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
For weights \(\xi\) on \(\A\) let
\(d_\xi(v)=\sum_{Q\in\A}\xi_Qd_Q(v)\).
Take \(v\in Z\). If \(Z\) is full or \(v\) is good, then \(v\)
lists no empty color. Set \(D_v=L(v)\cap(\A\setminus\{Z\})\), so
\(|D_v|\ge a-1\). Each \(Q\in D_v\setminus\Mov(v)\) contains a
neighbor, and \(1-\rho_Q\ge0\). It follows that
\[
 \begin{aligned}
 d_A(v)-d_\rho(v)
 &\ge\sum_{Q\in D_v}(1-\rho_Q)
                -\sum_{Q\in\Mov(v)}(1-\rho_Q)\\
 &\ge a-1-j+\rho_Z-\sum_{Q\in\Mov(v)}(1-\rho_Q).
 \end{aligned}
\]
Equivalently,
\begin{equation}\label{eq:forward}
 \tau_v\le j-\rho_Z-d_\rho(v)+\sum_{Q\in\Mov(v)}(1-\rho_Q).
\end{equation}
At a good vertex the last sum vanishes. For a bad vertex in a
short class \(R\), the list might contain unused colors. Here we
use only \(d_\rho(v)\le d_A(v)\) and \(\rho_R=0\), obtaining
\begin{equation}\label{eq:shortbad}
              \tau_v\le j-d_\rho(v)+(a-1-j).
\end{equation}

Sum \eqref{eq:forward} and \eqref{eq:shortbad} with weight
\(\lambda_Z\) at each \(v\in Z\). Every root with \(f_R>0\)
has size \(s-1\), by Lemma~\ref{lem:dom}(5). Thus
\begin{equation}\label{eq:mass}
 \sum_{Z\in\A}\lambda_Z|Z|=(z+c_*)s-1-p-(s-1)F .
\end{equation}
The symmetry of adjacency gives the key identity
\begin{equation}\label{eq:symmetry}
 \sum_{Z\in\A}\lambda_Z\sum_{v\in Z}d_\rho(v)
     =\sum_{W\in\Af}\rho_W\sum_{v\in W}d_\lambda(v) .
\end{equation}
Indeed, an edge between \(Z\) and \(W\) contributes
\(\lambda_Z\rho_W+\lambda_W\rho_Z\) on either side.

For a full class \(W\) and \(v\in W\), at least \(a\) colors of
\(\A\) are listed, including \(W\). The total deficit
\(\sum_{Q\in\A}(1-\lambda_Q)\) is \(c-c_*+F\). Hence the listed
accessible classes other than \(W\) have \(\lambda\)-weight at
least \(a-(c-c_*+F)-\lambda_W=z+c_*-F-\lambda_W\). Subtracting
the possible moves gives
\begin{equation}\label{eq:backward}
 d_\lambda(v)\ge z+c_*-F-\lambda_W-\sum_{Q\in\Mov(v)}\lambda_Q .
\end{equation}

After reversing the count in \eqref{eq:symmetry}, each move of
\(v\) in a full class \(W\) to \(Q\) contributes
the error
\[
                  \lambda_W(1-\rho_Q)+\rho_W\lambda_Q
\]
from \eqref{eq:forward} and \eqref{eq:backward} together. At a
full root both \(\lambda_W\) and \(\rho_W\) vanish. At any other
ignored full class, \(\lambda_W=0\) and every possible target lies
in the same component, by \eqref{eq:targets}. All its classes have
zero \(\lambda\)-weight, including the short root if present. For
\(W\in\C\) we have \(\lambda_W=1\) and \(\lambda_Q\le1\), so
the displayed error is at most \(1+\rho_W-\rho_Q\).
Since this is nonnegative and \(\Mov(v)\subseteq\T(W)\), the
total error at \(v\) is at most \(\ds(W)\), and it vanishes at
good vertices.

The term \(-s\sum_{W\in\Af}\lambda_W\rho_W\) from
\eqref{eq:forward} cancels the corresponding positive term from
\eqref{eq:backward}. By \eqref{eq:mass}, the remaining constant is
\[
 j\bigl((z+c_*)s-1-p-(s-1)F\bigr)-sj(z+c_*-F)=j(F-1-p).
\]
Together with the bad vertices in \eqref{eq:shortbad} and the
move errors just bounded, this gives \eqref{eq:reverse}.
\end{proof}

\subsection{Combining the bounds}
We now have three choices to make. The reverse weights must total
at least \(\eps\) to absorb the bad vertices at short roots. At a
controlled full class we would like \(m\alpha_W\ge\ds(W)\) for the
same reason. Increasing \(\alpha_W\), however, makes each incident
transfer more expensive.
We require for every pair \(W,V\in\C\) with \(\idom(V)=W\) that
\begin{equation}\label{eq:compatibility}
                          \alpha_W+\alpha_V\le1 .
\end{equation}
For \(R\in\A_0\) put
\[
 \amax=\max\bigl(\{0\}\cup
        \{\alpha_W: W\in\C,\ \idom(W)=R\}\bigr).
\]
Writing \(t_+=\max\{t,0\}\), define
\[
\begin{aligned}
 \Pi_1&=\sum_{W\in\C}(\ds(W)-m\alpha_W)_+N_W,
 &\Pi_2&=\sum_{R\in\A_0}(\amax-f_R)_+O_R,\\
 \Sig&=\sum_{W\text{ ignored}}(2-E_W)\ge0 .
\end{aligned}
\]
We keep both errors explicit. Our choices will always give
\(\Pi_1=0\), but it will be useful to allow \(\Pi_2>0\) at a
short root sending few units.

\Needspace{12\baselineskip}
\begin{proposition}[Master inequality]\label{prop:master}
With the choices of Lemma~\ref{lem:reverse}, suppose \(j\ge\eps\)
and \(\alpha_W\in[0,1]\) for \(W\in\C\) satisfy
\eqref{eq:compatibility}. Then
\begin{equation}\label{eq:master}
\begin{aligned}
 &2(z-1)+(\gamma+j)p+M+M_H
       +\sum_{W\in\C}(1+\alpha_W)+\Sig\\
 &\hspace{4em}\le(\gamma+j+2)(F-1)+\Pi_1+\Pi_2 .
\end{aligned}
\end{equation}
In particular, when \(\Pi_1=\Pi_2=0\),
\begin{equation}\label{eq:simple}
             2z-2+c_*+M+\Sig\le(\gamma+j+2)(F-1).
\end{equation}
\end{proposition}
\begin{proof}
Use \eqref{eq:mixture} for \(W\in\C\), and write \(E_W=2-(2-E_W)\)
for each ignored full class. At a short root use
\[
             E_R\le(1-f_R)(T_R-mN_R+O_R)+f_R(\gamma+2).
\]
This is \eqref{eq:out} when \(f_R=0\). Otherwise
\(|R|=s-1\), so we can mix \eqref{eq:out} and \eqref{eq:capshort}.

A unit transferred from \(W\in\C\) to \(V\) has net coefficient
\(\alpha_W+\alpha_V-1\le0\). A unit from a controlled short
root \(R\) to \(W\) has coefficient \(\alpha_W-f_R\), giving
at most \(\Pi_2\) in total. In ignored components no transfer
appears. This accounts for every unit by Lemma~\ref{lem:dom}(4).

The degree terms sum to the left side of \eqref{eq:reverse}.
After substitution, the coefficient of
\(\sum_{R\in\A_0}(1-f_R)N_R\) is \(a-1-j-m=\eps-j\le0\).
The remaining terms in the bad vertices are bounded by \(\Pi_1\).
Consequently
\[
\begin{aligned}
 \sum_{Z\in\A}E_Z
 &\le 2(c-c_*)-\Sig+\sum_{W\in\C}(1-\alpha_W)
            +(\gamma+2)F\\
 &\hspace{1.6em}+j(F-1-p)+\Pi_1+\Pi_2 .
\end{aligned}
\]
Comparing with \eqref{eq:total} and using \(a-c=z\) gives
\[
\begin{aligned}
 2z+(\gamma+j)(1+p)+M+M_H
     +\sum_{W\in\C}(1+\alpha_W)+\Sig
 \le (\gamma+j+2)F+\Pi_1+\Pi_2 .
\end{aligned}
\]
Subtract \(\gamma+j+2\) to obtain \eqref{eq:master}. Dropping
nonnegative terms when both errors vanish gives \eqref{eq:simple}.
\end{proof}

\section{Matching deficiency and the prefix--tail decomposition}\label{sec:trees}
Write \(\nu(T)\) for the maximum matching size of a tree or forest
\(T\). In a component of \(\D\) call the number of full classes
minus the maximum matching size its \emph{deficiency}. Every child
endpoint of a matching is full. Thus the deficiency counts the full
classes that are not child endpoints of a fixed maximum matching.
It is additive over components.

Lemmas~\ref{lem:matching} and~\ref{lem:dom}(2) give
\(\nu(\D)\ge\hh\), trivially so if \(\hh\le0\). Since
\(c=m+\hh-1-z\), \(\hh\le m\) and \(z\ge2\), it follows that
\begin{equation}\label{eq:deficiency}
       0\le c-\nu(\D)\le m-z-1,\qquad c\le2m-3 .
\end{equation}
In particular \(m\ge z+1\). Among the children of any given \(P\)
at most one can be a child endpoint of the matching, since each
would have to be matched to \(P\). Hence
\begin{equation}\label{eq:branch}
       |\{W:\idom(W)=P\}|\le c-\nu(\D)+1\le m-z\le m-2 .
\end{equation}

\Needspace{8\baselineskip}
\begin{lemma}[Saving at a deepest parent]\label{lem:saving}
In any nontrivial component \(T\) of \(\D\),
\[
               \sum_{\substack{W\in V(T)\\ W\text{ full}}}(2-E_W)
                       \ge m+1 .
\]
\end{lemma}
\begin{proof}
Take a deepest vertex \(P\) with children. All its \(d\) children
are leaves, so \(e(P)=d\), where \(1\le d\le m-2\) by
\eqref{eq:branch}. Each child \(W\) is full,
has \(O_W=0\), and contains the bad vertex \(p_W\). At good vertices
\(\tau_v\le0\), and at bad vertices of \(W\) we have
\(\tau_v\le|\Mov(v)|\le d\) by \eqref{eq:targets}. Thus
\eqref{eq:out} gives \(E_W\le(d-m)N_W\le d-m\).
Over the \(d\) children the saving is at least
\[
 d(m+2-d)=(m+1)+(d-1)(m+1-d)\ge m+1.
\]
All other full classes contribute nonnegative amounts by
\eqref{eq:capfull}.
\end{proof}

\subsection{Regular and exceptional components}
Each component with a full root contributes at least one, since
the root cannot be a child endpoint. Let \(v_0\) count these
components, including isolated full roots.

Index the nontrivial trees with short root by \(T_i\). Write
\(R_i\) for the root, \(d_i\) for the number of full classes,
\(\nu_i=\nu(T_i)\) and \(\ell_i=d_i-\nu_i\). As \(T_i\)
has \(d_i+1\) vertices,
\begin{equation}\label{eq:half}
        \nu_i\le\floor{\frac{d_i+1}{2}},\qquad
        \ell_i\ge\floor{\frac{d_i}{2}} .
\end{equation}
Say that \(T_i\) is \emph{regular} if
\begin{equation}\label{eq:regular}
                  d_i\le m-1\qquad\text{and}\qquad 2\ell_i\le m-1 ,
\end{equation}
and \emph{exceptional} otherwise. An exceptional tree has
\(\ell_i\ge\lfloor m/2\rfloor\), by \eqref{eq:half} if \(d_i\ge m\)
and directly otherwise. Also \(d_i\ge\ell_i+1\) since \(\nu_i\ge1\).

There is at most one exceptional tree. Two would
contribute deficiency at least \(2\lfloor m/2\rfloor\ge m-1\),
whereas \eqref{eq:deficiency} allows at most \(m-z-1\le m-3\).

Control exactly the regular trees. Let \(\iota=1\) if an exceptional
tree \(T_g\) exists and \(\iota=0\) otherwise, setting \(d_g=\ell_g=0\)
in its absence. When \(\iota=1\), Lemma~\ref{lem:saving} gives the
last of the bounds
\begin{equation}\label{eq:exception}
 \ell_g\ge\floor{\frac m2},\qquad d_g\ge\ell_g+1,\qquad
 \Sig\ge m+1 .
\end{equation}

\subsection{Choosing weights within a regular tree}
If the reverse weights were zero throughout a tree, the price
needed at a child of its root would be \(d_i/m\) to make its term
in \(\Pi_1\) vanish. Assigning weight one to a tail reduces this
price. The division must also respect \eqref{eq:compatibility} on
both sides of the boundary. Far enough down a branch we can afford
to charge for the entire target set and one extra unit for a move
back across the boundary. This is the reason for the split rule
below.

\Needspace{6\baselineskip}
\begin{lemma}[Prefix--tail decomposition]\label{lem:prefix}
Let \(T\) be a regular tree with short root \(R\), \(d\) full classes
and deficiency \(\ell\). Its full classes can be partitioned into a
prefix \(X_T\), closed under taking full ancestors, and a tail \(Y_T\)
with the following properties. Write \(x_T=|X_T|\).
\begin{enumerate}
\item \(x_T\le\ell+1\).
\item Set \(\rho=0\) on \(X_T\) and \(\rho=1\) on \(Y_T\).
Then \(\alpha_W=\ds(W)/m\) lies in \([0,1]\) for every full class
and satisfies \eqref{eq:compatibility}.
\item Every child of \(R\) has price \(x_T/m\).
\item If \(x_T=\ell+1\) and \(d\le m-2\), one can increase the
sum of the reverse weights on \(T\) by one, with common price
\((x_T+1)/m\) at the children of \(R\). The new prices belong
to \([0,1]\), satisfy \(m\alpha_W\ge\ds(W)\), and obey
\eqref{eq:compatibility}.
\end{enumerate}
\end{lemma}
\begin{proof}
Write \(d(P)=e(P)\) within \(T\). Call \(P\) a \emph{splitting parent}
if it has a child and
\begin{equation}\label{eq:split}
              d(P)+\max_{V\text{ child of }P}d(V)\ge m .
\end{equation}
Since \(d(V)\le d(P)-1\), a splitting parent has \(d(P)>m/2\).
Two incomparable vertices have disjoint descendant sets, so
\(d\le m-1\) puts all splitting parents on one chain. The parent
of a splitting parent \(P\), if present, has at least \(d(P)+1\)
descendants and hence also splits. Take as \(X_T\)
the children of \(R\) and of all splitting parents. The rest form \(Y_T\).

The prefix is closed under taking full ancestors. Each prefix vertex
with children has them either all in the prefix or all in the tail
(Figure~\ref{fig:prefix}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.34cm,y=1cm,font=\small,
  pre/.style={draw=ink,fill=ink,circle,text=white,minimum size=6.4mm,inner sep=0pt},
  tail/.style={draw=ink,fill=white,circle,line width=.8pt,minimum size=6.4mm,inner sep=0pt},
  branch/.style={line width=.65pt,slate}]
 \draw[branch] (0,0)--(1,0)--(2,0)--(3,0)--(7,0)
               (0,0)--(1,-1.05) (1,0)--(2,-1.05);
 \draw[ink!22,line width=3.4pt] (0,0)--(1,-1.05) (1,0)--(2,-1.05)
                              (2,0)--(3,0) (4,0)--(5,0) (6,0)--(7,0);
 \node[draw=ink,fill=ink!8,minimum size=6.4mm,inner sep=0pt] at (0,0) {\(R\)};
 \node[pre] at (1,0) {\(A\)};
 \node[pre] at (1,-1.05) {\(B\)};
 \node[pre] at (2,0) {\(C\)};
 \node[pre] at (2,-1.05) {\(D\)};
 \foreach \i/\v in {3/E,4/F,5/G,6/H,7/I}
     \node[tail] at (\i,0) {\(\v\)};
 \foreach \i/\v in {0/9,1/7,2/5,3/4,4/3,5/2,6/1,7/0}
     \node at (\i,.65) {\(\v\)};
 \node[left] at (-.35,.65) {\(d(P)\)};
 \draw[slate,dashed] (2.5,-1.43)--(2.5,.98);
 \node[ink] at (1.25,-1.95) {Prefix \(\rho=0\)};
 \node[ink] at (5,-1.95) {Tail \(\rho=1\)};
\end{tikzpicture}
\caption{A regular tree with \(m=10\). The five thick edges form
a maximum matching, so \(d=9\) and \(\ell=4\). The numbers above
the top row count strict descendants. Only \(R,A\) split. The
four filled vertices form the prefix. At the boundary,
\(\ds(C)=2\) and \(\ds(E)=6\), while the next edge has
\(\ds(E)+\ds(F)=6+4=m\).}
\label{fig:prefix}
\end{figure}

\smallskip
\noindent\emph{Step 1. Bounding the prefix.}
Fix a maximum matching of \(T\). For a set \(U\) write \(h(U)\)
for the number of child endpoints of matching edges in \(U\).
Exactly \(\ell\) full vertices are not child endpoints.
If no parent splits, \(X_T\) consists of the children of \(R\),
at most one of which is a child endpoint. This proves the bound
in this case.

Otherwise choose the deepest splitting parent \(Q\), put \(q=d(Q)\),
and choose a child \(V\) with \(r'=d(V)\) and \(q+r'\ge m\).
The only prefix vertices strictly below \(Q\) are its children.
At most one edge can match \(Q\) to a child. All other edges with
child endpoint in \(X_T\) lie in
\(U=V(T)\setminus\desc_{\D}(Q)\), of size \(d-q+1\).
If \(Q\) is matched to a child, the other edges also avoid \(Q\).
In either case
\begin{equation}\label{eq:prefixmatched}
 h(X_T)\le
 \max\left\{1+\floor{\frac{d-q}{2}},\floor{\frac{d-q+1}{2}}\right\}
 =1+\floor{\frac{d-q}{2}} .
\end{equation}
Since \(Q\) is deepest, every vertex of
\(S_V=\desc_{\D}(V)\) lies in the tail. Each matching edge with
child endpoint there lies in \(S_V\cup\{V\}\). Thus
\begin{equation}\label{eq:tailmatched}
 h(S_V)\le\ceil{\frac{r'}2},\qquad
 |S_V|-h(S_V)\ge\floor{\frac{r'}2}.
\end{equation}
Since \(X_T\) and \(S_V\) are disjoint,
\(\ell\ge x_T-h(X_T)+|S_V|-h(S_V)\).
By \eqref{eq:prefixmatched} and \eqref{eq:tailmatched},
\begin{equation}\label{eq:prefixbound}
 x_T-\ell\le1+\floor{\frac{d-q}{2}}-\floor{\frac{r'}2}.
\end{equation}
The vertices below \(V\) that are not child endpoints compensate
for the matching edges above \(Q\). Indeed \(d-q\le r'-1\), since \(d\le m-1\) and \(q+r'\ge m\).
Thus \eqref{eq:prefixbound} gives \(x_T\le\ell+1\). If \(d\le m-2\), then
\(d-q\le r'-2\), so the bound improves to \(x_T\le\ell\)
whenever a splitting parent exists.

\smallskip
\noindent\emph{Step 2. Computing the prices.}
Use the weights in part~\textup{(2)} of the lemma, with \(\rho_R=0\).
For \(W\in X_T\) with parent \(P\), put
\(d_X(P)=|\desc_{\D}(P)\cap X_T|\).
In \(\T(W)\) the zero-weight vertices are \(P\) and the
\(d_X(P)-1\) other prefix descendants of \(P\). Hence
\begin{equation}\label{eq:prefixprice}
                  \ds(W)=d_X(P)\qquad(W\in X_T).
\end{equation}
In particular \(\ds(W)=x_T\) at each child of \(R\).
For \(W\in Y_T\), its parent \(P\) is distinct from \(R\)
and does not split. All strict descendants of \(P\) are in the
tail. Only \(P\) itself can have weight zero in \(\T(W)\), so
\begin{equation}\label{eq:tailprice}
 \ds(W)=
 \begin{cases}
 d(P)+1 & P\in X_T,\\
 d(P)   & P\in Y_T
 \end{cases}
 \qquad(W\in Y_T).
\end{equation}
On the prefix \(\ds(W)\le x_T\le\ell+1\le(m+1)/2\le m\).
On the tail \(d(P)\le d-1\le m-2\), so \(\ds(W)\le m-1\).
Thus all prices are in \([0,1]\).

Let \(W\) be a full parent of \(V\), and \(P\) the parent of \(W\).
We check \(\ds(W)+\ds(V)\le m\) using
\eqref{eq:prefixprice} and \eqref{eq:tailprice}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If \(W,V\in X_T\), the sum is
\(d_X(P)+d_X(W)\le 2x_T-1\le2\ell+1\le m\).
\item If \(W\in X_T\) and \(V\in Y_T\), the strict descendants
of \(W\) are disjoint from the prefix descendants of \(P\).
The sum is \(d_X(P)+d(W)+1\le d(P)+1\le m\).
\item If \(W,V\in Y_T\), then \(P\) does not split. The sum
is at most \(d(P)+1+d(W)\le m\).
\end{enumerate}
Ancestor closure excludes the remaining orientation.

\smallskip
\noindent\emph{Step 3. Increasing the reverse weight.}
Suppose \(x_T=\ell+1\) and \(d\le m-2\).
By Step 1 there is no splitting parent. The \(x_T\) children
of \(R\) account for at least \(x_T-1=\ell\) full vertices
that are not child endpoints. Thus exactly one child \(W_0\)
is matched to \(R\), and every tail vertex is matched to its
parent. No two tail vertices can be parent and child, since
the upper one would then be incident with two matching edges.
Consequently all tail vertices have depth two. Each child of
\(R\) has at most one child, and \(W_0\) has none. In particular
\(|Y_T|\le x_T-1\).

Since \(x_T=\ell+1\ge1\), we have \(0<1/x_T\le1\).
Change \(\rho_W\) to \(1/x_T\) at every \(W\in X_T\), keeping
weight one on the tail. This adds exactly one to the sum. By
\eqref{eq:effective}, the new values are
\begin{equation}\label{eq:increase}
\begin{aligned}
 \ds(W)&=1+\frac1{x_T}+(x_T-1)+\frac{|Y_T|}{x_T}
          \le x_T+1 &&(W\in X_T),\\
 \ds(V)&=2-\frac1{x_T}<2 &&(V\in Y_T).
\end{aligned}
\end{equation}
Here \(\T(V)\) consists only of the parent of \(V\).
Set the prices to \((x_T+1)/m\) in the prefix and \(2/m\)
in the tail. We have \(x_T\le d\le m-2\).
If the tail is nonempty, then
\(x_T+1\le d\le m-2\), so \(x_T+3\le m\), giving
\eqref{eq:compatibility} on every full edge. If the tail is empty,
there are no such edges. If \(x_T=1\), the tail is empty and the sole child has price \(2/m\).
\end{proof}

\Needspace{10\baselineskip}
\section{Global choice of weights and completion of the proof}\label{sec:global}
The two constraints on the weights pull in opposite directions.
Increasing the total reverse weight \(j\) helps at the bad vertices
in short classes, but may raise the sum \(F\) of the root prices.
Once \(j\ge\eps\), if \(F\le1\) and both errors vanish, \eqref{eq:master} already gives
a contradiction. We first choose the weights to meet the requirement on \(j\), then
estimate the cost at the roots.

For each regular tree \(T_i\) use Lemma~\ref{lem:prefix}, and write
\(x_i=|X_{T_i}|\). Put
\[
 X=\sum_{T_i\text{ regular}}x_i,\qquad
 L_+=|\{i:T_i\text{ is regular and }x_i=\ell_i+1\}|.
\]
The integer \(L_+\) counts the trees for which the prefix uses one
more vertex than the deficiency. Summing the bounds
on \(x_i\) and using \eqref{eq:deficiency} yields
\begin{equation}\label{eq:X}
               X+v_0+\ell_g\le m-z-1+L_+ .
\end{equation}
The root bound \eqref{eq:roots} gives
\begin{equation}\label{eq:l}
                   L_++\iota\le u_d\le\frac{3z-1}{2}.
\end{equation}

\subsection{Meeting the reverse weight requirement}
Use the weights of Step 2 of Lemma~\ref{lem:prefix} on the regular
trees. In each component with a full root, put weight zero at the
root and one at every other vertex. On the \(d_g\) full classes
of the exceptional tree the weights are free in \([0,1]\).
The sum of the reverse weights outside that tree is
\(c-v_0-X-d_g\ge0\), since the full roots, regular prefixes
and exceptional full classes are disjoint. Hence every value of \(j\) in
\[
                   [c-v_0-X-d_g,\ c-v_0-X]
\]
is available, also when \(d_g=0\). The shortfall from the requirement
\(j\ge\eps\) is the nonnegative integer
\begin{equation}\label{eq:eta}
 \eta=\max\{0,\eps-(c-v_0-X)\}
     =\max\{0,X+v_0+z-m-1\}.
\end{equation}
Here \(\eps-c=z-m-1\).

If \(\eta=0\), then \(\eps\le c-v_0-X\). The larger of
\(\eps\) and \(c-v_0-X-d_g\) lies in the displayed interval.
Choose \(j\) equal to that value, with no change to a regular tree.
This includes the case \(d_g=0\), when the interval is a singleton.

Suppose now that \(\eta>0\). Then
\(\eps=\eta+c-v_0-X\ge\eta>0\).
Substitution of \eqref{eq:X} in \eqref{eq:eta} gives
\begin{equation}\label{eq:etaUpper}
      1\le\eta\le L_+-\ell_g-2\le L_+-2
      \qquad(\eta>0).
\end{equation}
When \(\eta>0\), at most one regular tree has \(d_i=m-1\), since
two would use \(2m-2>c\) full classes by \eqref{eq:deficiency}.
Thus at least \(L_+-1\ge\eta+1>\eta\) of the trees counted by \(L_+\)
have \(d_i\le m-2\) and qualify for Step 3 of Lemma~\ref{lem:prefix}.
Use weight one throughout the full classes of \(T_g\) if it exists.
Applying Step 3 to any \(\eta\) qualifying trees then raises \(j\)
from \(c-v_0-X\) to \(c-v_0-X+\eta=\eps\).

In all cases we can therefore arrange
\begin{equation}\label{eq:j}
 j=\begin{cases}
      \max\{\eps,c-v_0-X-d_g\} & \eta=0,\\
      \eps & \eta>0 .
    \end{cases}
\end{equation}
In particular \(j\ge\max\{0,\eps\}\).
At each controlled root take the common price of its children
as the initial price \(f_R^*=\amax\). The exceptional root has price
one and isolated short roots have price zero. The sum of these
prices is
\begin{equation}\label{eq:F}
                         F^*=\iota+\frac{X+\eta}{m}.
\end{equation}
Lemma~\ref{lem:prefix} ensures \(\Pi_1=\Pi_2=0\) for these choices.

\subsection{Case I. No shortfall}
Suppose \(\eta=0\). By \eqref{eq:eta} and \(z\ge2\),
\begin{equation}\label{eq:Xsmall}
                    X\le m+1-z-v_0\le m-1<m .
\end{equation}

\paragraph{Case I(a). No exceptional tree.}
Here \eqref{eq:F} gives \(F^*=X/m<1\). The left side of
\eqref{eq:simple} is at least \(2z-2>0\) and the right side is
negative since \(\gamma+j+2>0\).

\paragraph{Case I(b). One exceptional tree.}
Now \(0\le F^*-1=X/m<1\). Use \eqref{eq:X},
\(2\ell_g\ge m-1\) and \(2L_+\le3z-3\), the last two by
\eqref{eq:exception} and \eqref{eq:l}. We obtain
\begin{equation}\label{eq:Xexception}
 2X\le 2m-2z-2-2\ell_g+2L_+-2v_0\le m+z-4 .
\end{equation}
We also have
\begin{equation}\label{eq:jUpper}
                       j+2\le m+(m/2-X)_+ .
\end{equation}
Indeed \(\eps+2=\hh\le m\), while
\(c\le2m-3\) and \(d_g\ge(m+1)/2\) give
\(c-v_0-X-d_g+2\le3m/2-X\). This bounds both entries in
\eqref{eq:j}. Since \(X/m<1\), the dichotomy~\eqref{eq:dichotomy}
gives \((b-m)X/m\le M\). Apply \eqref{eq:simple}, cancel this
part of the coefficient, and use \(\Sig\ge m+1\). We obtain
\[
\begin{aligned}
 2z-2+c_*+m
 &< 3X+(m/2-X)_+X/m\\
 &\le X+\max\{m,2X\}\\
 &\le c_*+m+z-2 .
\end{aligned}
\]
For the middle inequality use \(X/m\le1\) and
\(2X+2(m/2-X)_+=\max\{m,2X\}\). The last uses \(X\le c_*\),
\eqref{eq:Xexception} and \(z\ge2\). This is a contradiction.

\subsection{Case II. Positive shortfall}
Suppose \(\eta>0\). By \eqref{eq:etaUpper}, \(L_+\ge3\), so
\eqref{eq:l} gives \(z\ge3\). By \eqref{eq:deficiency},
\(m\ge z+1\ge4\). Now \(j=\eps\ge\eta>0\), \(3\le\hh\le m\),
and \(\gamma+j+2=b+m+\hh=:P_0>0\). Define
\begin{equation}\label{eq:theta}
              \theta=m(F^*-1)=X+\eta-(1-\iota)m .
\end{equation}
From \eqref{eq:eta} and \eqref{eq:X},
\[
\begin{aligned}
 X+\eta
 &=2(X+v_0)-v_0+z-m-1\\
 &\le m+2L_+-z-3-2\ell_g-v_0 .
\end{aligned}
\]
When \(\iota=0\) this gives \(\theta\le 2L_+-z-3-v_0\).
When \(\iota=1\) use \(2\ell_g\ge m-1\) to get
\(\theta\le2L_+-z-2-v_0\). In either event
\begin{equation}\label{eq:thetaUpper}
                         \theta\le2L_+-z-2 .
\end{equation}

Let \(n_1\) count the one-edge trees with short root and \(n_2\)
the two-edge stars with short root at the center. Since \(m\ge4\),
both types are regular. Their triples \((d_i,\ell_i,x_i)\) are
\((1,0,1)\) and \((2,1,2)\), respectively, so both are counted
by \(L_+\). A two-edge path rooted at an end has triple \((2,1,1)\).
Indeed its middle vertex has one descendant and does not split.
All other trees counted by \(L_+\) have at least three full classes.
Consequently
\begin{equation}\label{eq:stars}
 c_*\ge n_1+2n_2+3(L_+-n_1-n_2)=3L_+-2n_1-n_2,\qquad
 c_*+n_1\ge2L_+ .
\end{equation}
Every tree counted by \(L_+\) except a one-edge tree contributes
at least one to the deficiency by \eqref{eq:half}. Hence
\eqref{eq:deficiency} gives
\begin{equation}\label{eq:starbudget}
                  m\ge z+1+L_+-n_1\ge z+1+n_2 .
\end{equation}

\paragraph{How much can a small star send?}
Keep every reverse weight and every full-class price fixed. At a
controlled root we can replace \(f_R^*=\amax\) by zero. This lowers
the main term on the right of \eqref{eq:master} by \(P_0 f_R^*\)
and increases \(\Pi_2\) by \(O_R f_R^*\). Thus the net saving is
\((P_0-O_R)f_R^*\), independently at each root.

For a child \(W\) of \(R\), each unit entering \(W\) comes from a
distinct heavy neighbor of \(p_W\). By \eqref{eq:recipient} and
\eqref{eq:targets}, \(I_W\le d_B(p_W)\le b+e(R)\).
There is a second bound independent of \(b\). Each heavy vertex has
at most one solo hit in \(R\), so \(O_R\le |H|=ms+1\). Summing the
incoming counts at the children and using this second bound gives
\begin{equation}\label{eq:starout}
 O_R\le
 \begin{cases}
  1+\min\{b,ms\} &\text{on a one-edge tree},\\
  2(b+2) &\text{on a two-edge star}.
 \end{cases}
\end{equation}
In particular, setting the price to zero on every one-edge tree
saves at least
\begin{equation}\label{eq:oneedge}
            \frac{m+\hh-1+(b-ms)_+}{m}\,n_1 ,
\end{equation}
since \(f_R^*\ge1/m\). The extra saving for \(b>ms\) will let us
handle arbitrarily many inaccessible classes.

\paragraph{Eliminating \(b\) from the bound.}
Write \(D=2z-2+c_*\). We show that in all cases
\begin{equation}\label{eq:twoA}
 D\le \left(2+\frac{\hh}{m}\right)\theta
       -\frac{m+\hh-1}{m}n_1-\frac{\hh-4}{m}n_2 .
\end{equation}
If \(b=m\), then \(P_0=2m+\hh\). For a two-edge star,
\(P_0-O_R\ge\hh-4\) and \(f_R^*\ge2/m\).
Set its price to zero when \(\hh>4\), leaving it unchanged otherwise.
This saves at least \((\hh-4)/m\) per star. Now
\eqref{eq:master} and \eqref{eq:oneedge} give \eqref{eq:twoA}.

Suppose \(b>m\), so \(M\ge b\). We need only the one-edge savings.
Put \(q=(\theta-m)_+\). The two bounds we need are
\begin{equation}\label{eq:q}
                  q\le n_1,\qquad (s-1)q\le z-1 .
\end{equation}
For \(q=0\) both hold. Suppose \(\theta>m\). Then \eqref{eq:thetaUpper}
and \eqref{eq:starbudget} give
\(q\le L_+-2z-3+n_1<n_1\), by \eqref{eq:l}.
An exceptional tree would give \(m\ge z+1+\ell_g\ge z+1+(m-1)/2\)
by \eqref{eq:deficiency} and \eqref{eq:exception}. This forces
\(m\ge2z+1\), contradicting \(m<\theta\le 2L_+-z-2\le2z-3\).
Thus \(\iota=0\).
By \eqref{eq:eta} and \eqref{eq:theta},
\[
 q=2\eta-z-v_0+1-m\le\eta-z-v_0-1\le L_+-z ,
\]
where \(m\ge\hh=\eps+2\ge\eta+2\) and \(\eta\le L_+-2\).
Now \((s-1)L_+\le zs-1\) by \eqref{eq:roots}, proving \eqref{eq:q}.

After applying \eqref{eq:oneedge} and subtracting \(M\) in
\eqref{eq:master}, the terms beyond
\((2+\hh/m)\theta-(m+\hh-1)n_1/m\) are bounded above by
\[
\begin{aligned}
 \frac{(b-m)\theta-(b-ms)_+ n_1}{m}-M
 &\le -m+\frac{(b-m)q-(b-ms)_+ n_1}{m}\\
 &\le -m+(s-1)q\\
 &\le -m+z-1\le -n_2 .
\end{aligned}
\]
Here \(b-m\le m(s-1)+(b-ms)_+\), and the last two lines use
\eqref{eq:q} and \eqref{eq:starbudget}. Since \(\hh\le m\), this
proves \eqref{eq:twoA} also for \(b>m\).

\paragraph{The final count.}
Set \(t=\hh/m\in[0,1]\). Combining the two bounds in \eqref{eq:stars} with weights
\(t\) and \(1-t\) gives \(c_*+(1+t)n_1+t n_2\ge(2+t)L_+\).
By \eqref{eq:l} and \eqref{eq:starbudget},
\[
 n_1+4n_2\le (3z-1)/2+4(m-z-1)<4m .
\]
Moving the star terms in \eqref{eq:twoA} to the left gives
\[
 2z-2+(2+t)L_+
 \le (2+t)\theta+\frac{n_1+4n_2}{m}
 < (2+t)\theta+4 .
\]
Thus \(0\le 2z-6<(2+t)(\theta-L_+)\), since \(z\ge3\).
In particular \(\theta>L_+\), so by \eqref{eq:thetaUpper} and
\eqref{eq:l},
\[
 2z-6<3(\theta-L_+)\le3(L_+-z-2)\le\tfrac32(z-5)<2z-6 .
\]
This contradiction completes the proof of the Main Theorem.
\hfill\(\square\)

\section{Why three paths do not obstruct the bound}\label{sec:paths}
Peng and Wu~\cite[Theorem~4]{PW} give numerical incidence data for
one maximal independent set with a vertex in each of the \(6000\)
clique components of \(G[H]\). These data describe one choice of representatives, with no claim
of simultaneous realizability. We give two obstructions to realizing
them in an extremal coloring satisfying the exchange conditions. Here \(r=4031\), \(k=4032\),
\(s=3000\), \(p=0\), \(M=b=4000\), \(b'=18\), \(a=32\),
\(c=29\) and \(z=3\).
Since \(M=b\), Section~\ref{sec:deletion}
gives \(\HH=\B'\), \(m=18\), \(\eps=13\) and \(\hh=15\).

Suppose \(\F\) contains three disjoint paths of lengths \(13,13,3\),
each rooted at a short endpoint. Assume in addition that every
path edge is genuine. This does not follow from the choice of \(\F\).
By Lemma~\ref{lem:dom}(2) the paths then determine the parents of
all \(29\) full classes in \(\D\), so they are its only nontrivial
components. The roots use \(3(s-1)\) of the
\(3s-1\) short-class vertices in \eqref{eq:sizes}. Figure~\ref{fig:paths}
places the other two in one isolated short class.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.635cm,y=.86cm,font=\small]
 \foreach \row/\len/\cut/\rt/\num in {3/13/4/1/9,2/13/4/2/9,1/3/1/3/2}{
   \draw[slate,line width=.7pt] (0,\row)--(\len,\row);
   \draw[draw=ink,fill=ink!8,line width=.7pt] (-.19,\row-.14) rectangle (.19,\row+.14);
   \node[left] at (-.35,\row) {\(R_{\rt}\)};
   \foreach \i in {1,...,\len}{
      \ifnum\i>\cut
          \draw[draw=ink,fill=white,line width=.8pt] (\i,\row) circle[radius=3.3pt];
      \else
          \filldraw[draw=ink,fill=ink] (\i,\row) circle[radius=3.3pt];
      \fi
   }
   \draw[slate,densely dashed] (\cut+.5,\row-.33)--(\cut+.5,\row+.33);
   \node at (14.9,\row) {\(\cut/18\)};
   \node at (17.4,\row) {\(\num\)};
 }
 \node at (14.9,3.83) {\(f_R\)};
 \node at (17.4,3.83) {\(\sum\rho_W\)};
 \draw[draw=ink,fill=ink!8,line width=.7pt] (-.19,-.1) rectangle (.19,.18);
 \node[right] at (.44,.04) {isolated short class};
 \filldraw[ink] (6.6,.04) circle[radius=3.3pt];
 \node[right] at (7,.04) {prefix};
 \draw[draw=ink,fill=white,line width=.8pt] (10,.04) circle[radius=3.3pt];
 \node[right] at (10.4,.04) {tail};
 \draw[slate] (13.6,.52)--(18.6,.52);
 \node at (14.9,.04) {\(1/2\)};
 \node at (17.4,.04) {\(20\)};
\end{tikzpicture}
\caption{On the three paths a matching can use \(7+7+2=16\)
edges, exceeding the requirement \(\hh=15\). The dashed cuts
leave only nine full classes in the prefixes. The twenty remaining
classes supply reverse weight without increasing the root prices.}
\label{fig:paths}
\end{figure}

\Needspace{9\baselineskip}
\paragraph{The reverse count.}
The deficiencies are \(6,6,1\), so all three trees are regular.
A parent with \(d\) descendants splits exactly when \(2d-1\ge18\),
or \(d\ge10\). Including each root's child gives prefix sizes
\(4,4,1\) and tail sizes \(9,9,2\). Thus \(X=9\), \(j=20\ge\eps\),
\(F=9/18=1/2\) and \(\Pi_1=\Pi_2=0\). Dropping \(M+\Sig\ge0\)
from \eqref{eq:simple} gives
\[
 33=2(z-1)+c_*\le(4000+18+20+2)(-1/2)=-2020 .
\]
This calculation needs neither the value of \(s\) nor the internal edges of \(H\).

\paragraph{A second obstruction, independent of the paths.}
The same data prescribe \(G[H]\) as the disjoint union of \(5999\)
copies of \(K_9\) and one \(K_{10}\), of total order \(54\,001=ms+1\).
For this argument we need no assumption on the shape of either
forest. Take \(\Omega=\varnothing\) and \(w_y=1/(1+d_y)\) in
\eqref{eq:partial}. Each clique contributes one to the sum of
the weights, so \(x=6000-s=3000\). Let \(\mathcal W\) consist of
the child endpoints of all genuine edges. Counting incidences at
their witnesses gives
\[
\begin{aligned}
 W_*:=\sum_{W\in\mathcal W}d_H(p_W)
 &=\sum_{y\in H} b_y(\varnothing)\\
 &\ge 9\sum_{y\in H}w_y b_y(\varnothing)\\
 &\ge 9\bigl(14(6000-3000)+29+2\bigr)=378\,279 .
\end{aligned}
\]
But there are at most \(c\) such witnesses, so
\(W_*\le c(k-1)=116\,899\). On the three specified genuine paths,
\eqref{eq:recipient} and \eqref{eq:targets} give the sharper bound
\(d_H(p_W)\le b+e(\idom(W))\), hence
\[
 W_*\le29\cdot4000+2\binom{14}{2}+\binom{4}{2}=116\,188 .
\]
The obstruction is already present in the total number of incidences
required at the witnesses when all vertices of \(H\) are counted.

\Needspace{20\baselineskip}
\appendix
\section{Two auxiliary theorems}\label{sec:appendix}
We include proofs to make the argument independent of any
matching or coloring theorem. The proof of the second theorem
uses the exchange method of Kierstead and Kostochka~\cite{KK08}.

\begin{apptheorem}[Hall {\cite{Hall}}]\label{thm:hall}
A finite bipartite graph with parts \(X,Y\) has a matching covering
\(X\) if and only if \(|N(S)|\ge |S|\) for every \(S\subseteq X\).
\end{apptheorem}
\begin{proof}
The matched neighbors of \(S\) prove necessity. Conversely, take
a maximum matching and suppose it misses \(x\in X\). Direct
unmatched edges from \(X\) to \(Y\) and matched edges from \(Y\)
to \(X\). Let \(S\subseteq X\) and \(T\subseteq Y\) be the sets
reachable from \(x\), including \(x\) in \(S\). If any member of
\(T\) were unmatched, reversing the matching status along a simple
directed path to it would enlarge the matching. Thus every member
of \(T\) is matched into \(S\setminus\{x\}\). Conversely every
vertex of \(S\setminus\{x\}\) was reached by its matching edge.
This gives a bijection between \(T\) and \(S\setminus\{x\}\).
Every neighbor of \(S\) is in \(T\), either by an outgoing edge
or by the matching edge that reached its partner in \(S\). Hence
\(|N(S)|=|T|=|S|-1\), a contradiction.
\end{proof}

\Needspace{8\baselineskip}
\begin{apptheorem}[Hajnal--Szemer\'edi {\cite{HS}}]\label{thm:hs}
Let \(h\ge1\) be an integer. Every finite simple graph of maximum
degree at most \(h-1\) has a proper coloring in \(h\) colors whose
class sizes, counting empty classes, differ by at most one.
\end{apptheorem}
\begin{proof}
Call a coloring balanced if its class sizes differ by at most one.
Induct on \(h\), and for fixed \(h\) on \(n=|V(G)|\).
For \(h=1\) the graph is edgeless. For \(n\le h\) give the vertices
distinct colors. Assume \(n>h\ge2\). The induction hypothesis holds
for every smaller palette at every order under the corresponding
degree bound, and for \(h\) colors at every smaller order.
Fix \(h\) color names and suppose \(G\) has no proper balanced
coloring with this palette. Write
\[
 d=\lceil n/h\rceil\ge2,\qquad n=h(d-1)+t,\qquad 1\le t\le h.
\]
By induction on the order, \(G-v\) has a proper balanced coloring.
It has \(t-1\) classes of size \(d\) and \(h-t+1\) of size \(d-1\).
Since \(v\) has at most \(h-1\) neighbors, some color is absent
from its neighborhood. Inserting \(v\) in a class of size \(d-1\)
would give balance, settling in particular \(t=1\). Hence \(t\ge2\)
and insertion gives one excess class of size \(d+1\), \(t-2\)
classes of size \(d\) and \(h-t+1\ge1\) short classes of size \(d-1\).
This includes \(t=h\), when there is just one short class.

\paragraph{Moves and the extremal choice.}
Identify classes by their color names throughout the exchanges.
For distinct classes draw \(U\to W\) if some vertex of \(U\),
called a witness, has no neighbor in \(W\). A class is accessible
if it has a directed path to a short class, allowing length zero.
Every class on such a path is accessible by its suffix.
Among \emph{all} proper colorings of \(G\) with the fixed names
and the size counts just obtained, maximize the number \(a_0\)
of accessible names. The family is finite and nonempty by insertion.
The excess name may vary in this maximum. Let \(\A^*\) be the
accessible names, \(\B^*\) the other \(b_0=h-a_0\) names and
\(B\) the union of their classes for the chosen coloring.

Take a simple path \(C_0\to\cdots\to C_j\) ending at its first
short class. For \(j>0\) choose a witness of each arc and move
these vertices in reverse order of the arcs. The sources are
distinct, and each target is unchanged or has only lost a vertex
when the move occurs. Thus the moves are proper. The last class
gains one vertex, each intermediate class loses and gains one,
and \(C_0\) loses one. For \(j=0\) no move is needed.
A path from the excess class would therefore give balance. The
excess class lies in \(\B^*\) and all short classes lie in \(\A^*\).
Hence \(1\le b_0<h\) and \(|B|=b_0d+1\).

Each vertex of \(B\) meets every class of \(\A^*\), since otherwise
its class could move to an accessible class and hence reach a short one.
These \(a_0\) distinct neighbors leave at most \(h-1-a_0=b_0-1\)
neighbors in \(B\). For any \(y\in B\) the outer induction
therefore gives a proper balanced coloring of \(G[B\setminus\{y\}]\)
with the \(b_0\) names of \(\B^*\). Its order is \(b_0d\), so
each name is used exactly \(d\) times. These colors are disjoint
from the palette on \(V(G)\setminus B\).

\paragraph{Terminal classes.}
Call \(Z\in\A^*\) terminal if every other accessible class has
a path to a short class avoiding \(Z\). Suppose \(y\in B\) has
just one neighbor \(z\) in a terminal class \(Z\). Recolor
\(B\setminus\{y\}\) as above and leave \(z\) uncolored, putting
\(y\) in its place. The new class \(Z'=(Z\setminus\{z\})\cup\{y\}\)
is independent and has the old size, even if \(d=2\) and \(Z=\{z\}\).
All other classes of \(\A^*\) are unchanged. Their paths avoiding
\(Z\) use only these unchanged classes and hence survive.

If \(z\) missed some \(U\in\A^*\setminus\{Z\}\), take a simple
avoiding path from \(U\) to its first short class. For a positive
length path, shifting as above removes one vertex from \(U\) and
fills the last class. For length zero, \(U\) is already short.
In either case \(U\) now has size \(d-1\) and contains only
original members, so \(z\) can be inserted there. All classes then
have size \(d\) or \(d-1\), a contradiction. Thus \(z\) meets all
\(a_0-1\) other accessible classes in the original coloring, giving
\[
                     d_B(z)\le h-1-(a_0-1)=b_0 .
\]
In the partial coloring the name of \(Z'\) also remains accessible.
If \(Z'\) is short, use the path of length zero. Otherwise take a
simple path from the old \(Z\) to a short class. Its first target
is another accessible class, which \(z\) meets. Thus the first
witness differs from \(z\), remains in \(Z'\) and still misses its
unchanged target. The suffix avoids \(Z\) by simplicity, so the
whole path survives. All these paths use only names in \(\A^*\).

\paragraph{Counting terminal classes.}
In the chosen coloring let \(a_1\) count the terminal classes.
Suppose \(a_1<b_0\). We seek a terminal \(W\) with at most \(a_1\)
targets \emph{within} \(\A^*\). If all classes of \(\A^*\) are
terminal, any \(W\in\A^*\) has at most \(a_1-1\) such targets.

Otherwise order \(\A^*\) by increasing distance to the short
classes, breaking ties arbitrarily. Each shortest path to a short
class decreases that distance by one per step, so its positions
strictly decrease. Let \(U\) be the last nonterminal class. By
definition some \(W\in\A^*\setminus\{U\}\) must pass through \(U\)
on every path to a short class. If \(W\) preceded \(U\),
its decreasing path would avoid \(U\). Thus \(W\) comes later and
is terminal. An arc from \(W\) to an earlier class than \(U\),
followed by a decreasing path, would also avoid \(U\).
So the accessible targets of \(W\) lie among \(U\) and the classes
after \(U\) other than \(W\). All classes after \(U\) are terminal,
including \(W\), giving at most \(1+(a_1-1)=a_1\) targets.

Each \(w\in W\) must meet every other accessible class which is
not a target, since missing it would witness a move. Thus
\[
             d_B(w)\le h-1-(a_0-1-a_1)=b_0+a_1\le2b_0-1.
\]
Each \(y\in B\) meets \(W\) and divides one unit equally among its
neighbors there. If \(w\) is the sole neighbor in
\(W\) of any sender, the terminal exchange gives \(d_B(w)\le b_0\),
so \(w\) receives at most \(b_0\) units. Otherwise each incident
sender contributes at most \(1/2\), giving at most
\((2b_0-1)/2<b_0\) units. Summing over \(W\) yields
\[
                      b_0d+1=|B|\le b_0|W|\le b_0d ,
\]
a contradiction. This proves \(a_1\ge b_0\).

\paragraph{Two independent vertices with a common unique neighbor.}
Let \(\B_1\) consist of the classes reachable from the excess
class, including itself. These lie in \(\B^*\), since reaching an
accessible class would make the excess accessible. Put
\(b_1=|\B_1|\) and let \(B_1\) be their union. Then
\(1\le b_1\le b_0\) and \(|B_1|=b_1d+1\).
No move leaves \(\B_1\), since its target would also be reachable.
Every \(y\in B_1\) therefore needs a neighbor in each of the
\(a_0+b_0-b_1\) classes outside \(\B_1\). Let \(\sigma_y\) count
the terminal classes in which \(y\) has exactly one neighbor.
Each of the other \(a_1-\sigma_y\) terminal classes requires a
second neighbor. All these neighbors are outside \(B_1\), so
\[
 \begin{aligned}
 h-1&\ge d_{B_1}(y)+a_0+b_0-b_1+a_1-\sigma_y,\\
 \sigma_y&\ge a_1-b_1+1+d_{B_1}(y).
 \end{aligned}
\]
The excess class is independent. Extend it by adding vertices
of \(B_1\) with no neighbor in the current set until the resulting
independent set \(J\) is maximal. Then \(|J|\ge d+1\), and every
vertex of \(B_1\setminus J\) has a neighbor in \(J\). Hence
\(\sum_{y\in J}(1+d_{B_1}(y))\ge |B_1|=b_1d+1\).
Since \(a_1-b_1\ge b_0-b_1\ge0\),
\[
 \sum_{y\in J}\sigma_y
 \ge(a_1-b_1)|J|+b_1d+1
 \ge a_1d+(a_1-b_1)+1>a_1d .
\]
Associate each counted pair of a vertex and a terminal class with
the unique neighbor in that class. There are at most \(a_1d\)
possible recipients, and for fixed \(y\) different classes give
different recipients. Hence distinct \(y_1,y_2\in J\) have the same
unique neighbor \(z\) in a terminal class \(Z\).

\Needspace{15\baselineskip}
\paragraph{The final exchange.}
Recolor \(B\setminus\{y_1\}\) with exactly \(d\) vertices of each
name in \(\B^*\). Replace \(z\) by \(y_1\) in \(Z\), leaving \(z\)
uncolored. By the terminal exchange, every name of \(\A^*\),
including that of \(Z'=(Z\setminus\{z\})\cup\{y_1\}\), retains a
path to a short class within \(\A^*\). Let \(C\in\B^*\) be the
\emph{current} class of \(y_2\). Since \(N(y_2)\cap Z=\{z\}\)
and \(y_1y_2\notin E(G)\) by independence, \(y_2\) has no neighbor
in \(Z'\) and witnesses \(C\to Z'\).

By the terminal exchange \(z\) still meets every class of \(\A^*\)
other than \(Z'\). It sees \(Z'\) on \(y_1\) and \(C\) on \(y_2\).
Since \(z\) has at most \(h-1\) neighbors, it misses some name \(D\),
necessarily in \(\B^*\setminus\{C\}\). If \(b_0=1\) this is already
impossible. Otherwise insert \(z\) in \(D\), raising its size from
\(d\) to \(d+1\) and restoring the required class sizes.
Neither \(C\) nor any class of \(\A^*\) changes. All old accessible
names remain accessible and \(C\) is accessible via \(Z'\). This
contradicts maximality and completes both inductions.
\end{proof}

\Needspace{9\baselineskip}
\paragraph{Formalization.}
Every theorem, lemma, and obstruction in this paper is formalized end to end
without external hypotheses in Lean~4.35.0 with Mathlib (50~files,
7,835~lines; zero \texttt{sorry}, \texttt{admit}, custom axioms, or
\texttt{native\_decide}). Nineteen targets are audited in
\nolinkurl{KPW2003.Audit}: the Main Theorem
(\nolinkurl{KPW2003.kpw_equitable_list_coloring}, for finite lists including
order zero; trimming handles infinite lists), Lemma~\ref{lem:small}
(\nolinkurl{small_capacities_theorem}), Section~\ref{sec:exchange}~\eqref{eq:partial}
(\nolinkurl{weighted_partial_cover_bound}), Lemma~\ref{lem:dom}(1)
(\nolinkurl{dominator_forest_theorem}), Lemma~\ref{lem:prefix}
(\nolinkurl{prefix_tail_decomposition_theorem}), Section~6.3
(\nolinkurl{unified_shortfall_closure}), Section~\ref{sec:paths}
(\nolinkurl{section7_obstructions}), Theorems~\ref{thm:hall} and~\ref{thm:hs}
(\nolinkurl{hall_marriage_theorem}, \nolinkurl{hajnal_szemeredi_theorem}),
all nine native-Mathlib \texttt{rfl} specification gates, and
\nolinkurl{KPW2003.Audit.verified_bundle}. All 19 targets use only
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound},
pass \texttt{lake -{-}wfail build}, \texttt{leanchecker}, and
\texttt{leanchecker-paranoid}, and pass independent Rust \texttt{nanoda\_bin}
typechecking of all 13,738 declarations with zero errors.

\clearpage
\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, and take responsibility for the content of the paper. An AI assistant (Antigravity) contributed to proof exploration, verification scripting, Lean~4 formalization, and manuscript drafting.

\Needspace{12\baselineskip}
\begingroup
\small
\pdfbookmark[1]{References}{references}

\endgroup
\end{document}